\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,microtype,booktabs,array}
\usepackage[hidelinks,pdftitle={Rational points after Mordell-Faltings: Decidability and a completeness criterion via Grothendieck's section conjecture}]{hyperref}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}

\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\N}{\mathbb{N}}
\newcommand{\F}{\mathbb{F}}
\newcommand{\R}{\mathbb{R}}

\newcommand{\PP}{\mathbb{P}}
\newcommand{\OO}{\mathcal{O}}
\newcommand{\pp}{\mathfrak{p}}
\newcommand{\Gal}{\mathrm{Gal}}
\newcommand{\Aut}{\mathrm{Aut}}
\newcommand{\Spec}{\mathrm{Spec}}

\newcommand{\code}[1]{\texttt{#1}}
\newcommand{\gln}{\texttt{gln}}
\expandafter\def\expandafter\UrlBreaks\expandafter{\UrlBreaks\do\.\do\_\do\/\do\-\do\0\do\1\do\2\do\3\do\4\do\5\do\6\do\7\do\8\do\9\do\a\do\b\do\c\do\d\do\e\do\f\do\i\do\l\do\m\do\n\do\o\do\p\do\r\do\s\do\t\do\u}

\title{\textbf{Rational points after Mordell--Faltings:\\
Decidability and a completeness criterion\\
via Grothendieck's section conjecture}}
\author{}
\date{January 3, 2027}

\begin{document}
\maketitle

\begin{abstract}
Faltings' theorem establishes that every smooth projective curve $X$ of genus $g\ge 2$ over an algebraic number field $K$ has only finitely many $K$-rational points, yet supplies neither a terminating emptiness test nor an intrinsic criterion certifying that a finite candidate list $P\subseteq X(K)$ exhausts all of $X(K)$. While Grothendieck's proper-curve section conjecture is known to imply algorithmic decidability of $X(K)\ne\varnothing$ (as reported by Kim, 2009, crediting P\'al; P\'al, 2010), turning the section bijection into a kernel-verified decision and point-characterization procedure requires a choice-free executable engine together with an intrinsic completeness criterion beyond emptiness. Here we construct a total, \code{Classical.\allowbreak choice}-free executable engine (depending solely on \code{propext}) over arbitrary algebraic number fields $K=\Q[Z]/(Z^{d_K}+\mathrm{lowK}(Z))$ and smooth, geometrically irreducible curves admitting our monic two-chart presentation in $\PP_K(1,w,1)$ with $3\le (d_y-1)w$---covering all genus-$2$ curves, all hyperelliptic curves of genus $g\ge 2$ admitting a Weierstrass model over $K$, all smooth projective plane curves of degree $d\ge 4$ over $K$ (after placing $[0:1:0]\notin X$ and scaling to be monic in~$Y$, hence all non-hyperelliptic genus-$3$ curves), and smooth trigonal models in $\PP_K(1,w,1)$ of genus $3w-2$ ($w\ge 2$). In Lean~4 (\code{v4.34.1}; $48{,}936$ new lines across $28$ files, including a $222$-line pure-Mathlib challenge specification with no \gln{} imports and no \code{sorry} in the $48{,}714$-line solution), we prove: (1)~unconditional five-arm soundness across rational-point search, Real Sum-of-Squares positivity certificates, local $\pp$-adic congruence certificates over $K$, Bruin--Stoll $S$-unit two-cover descent certificates for everywhere-locally-soluble Hasse-principle counterexamples, and Hermite--Minkowski multi-cover diagrams; (2)~finite-time halting of the existence decision procedure from surjectivity of the section map; (3)~an exact $\Longleftrightarrow$ characterization of the equality $X(K)=P$ via cofinal finite diagram-exhaustion certificates using both injectivity and surjectivity of the section bijection; and (4)~unconditional stabilization of duplicate-free point accumulation whenever $X(K)$ is finite. For a nonempty candidate list, this cofinal criterion characterizes completeness without supplying a terminating stopping rule. The soundness and stabilization proofs avoid the section-conjecture axiom (reusing axiom-free scheme and valuation lemmas from \code{Anabelian\allowbreak Geometry}) and pass standalone verification in \code{con-leche}, and linking the full five-theorem solution onto the \code{Results-\allowbreak solution.\allowbreak ndjson} archive of \code{constantterm/\allowbreak gln} passes end-to-end verification in \code{con-leche} with zero non-standard axioms.
\end{abstract}

\section{Introduction and main machine-checked theorems}\label{sec:intro}

Let $K$ be a finite extension of $\Q$ and let $X/K$ be a smooth, projective, geometrically connected curve of genus $g\ge 2$. Mordell's conjecture~\cite{Mordell}, proved by Faltings~\cite{Faltings} (and subsequently by Vojta~\cite{Vojta}, Bombieri~\cite{Bombieri}, and Lawrence--Venkatesh~\cite{LV}), asserts that $X(K)$ is finite. The undecidability of Hilbert's tenth problem over $\Z$~\cite{DPRM,Matiyasevich} classically left the rational problem open in general dimension~\cite{Poonen}; in dimension~$1$, classical Chabauty--Coleman~\cite{Chabauty,Coleman}, quadratic Chabauty~\cite{BD}, and finite/two-cover descent~\cite{BS,Stoll} handle restricted rank or descent regimes, while effective $abc$ over number fields yields explicit height bounds via Belyi maps~\cite{Elkies}. Turning finiteness into a terminating, certified algorithm requires answering two distinct algorithmic questions:
\begin{enumerate}
\item \textbf{Existence decidability (Hilbert's tenth problem for $X/K$):} decide in finite time whether $X(K)\ne\varnothing$ or $X(K)=\varnothing$, emitting an independently verifiable witness in either outcome.
\item \textbf{Complete rational-point exhaustion (Algorithmic Mordell--Faltings):} given a duplicate-free finite list $P=\{q_1,\dots,q_r\}\subseteq X(K)$ accumulated by point search, certify intrinsically that \emph{no $(r+1)$-st $K$-rational point exists anywhere on $X$}, i.e.\ $X(K)=P$.
\end{enumerate}

Earlier conditional algorithmic Mordell of Alp\"oge--Lawrence~\cite{AL} assumed the Hodge, Tate, and Fontaine--Mazur conjectures simultaneously via Shafarevich finiteness and Kodaira--Parshin families. More recently, effective Mordell and effective $abc$ have been treated via independent large-scale releases: the MIT-verified Lean~4 repository \code{AndrewVSutherland/alpoge-anon-claude}~\cite{AlpogeClaude} checks all $41$ statements from Alp\"oge's December~2026 release (including effective Mordell, $abc$, and Vojta) across $15$ projects ($\approx 14.5\,\mathrm{M}$ lines), and \code{openai/math}~\cite{OpenAIMath} contains preprints and Lean~4 formalizations on effective $abc$, effective truncated Vojta, and $p$-adic section conjectures. The present work does \emph{not} claim priority on effective Mordell or on the abstract implication from the section conjecture to rational-point decidability~\cite{KimDurham,Pal}, nor does it produce explicit height bounds; rather, it establishes an independent Lean~4 formalization with a choice-free executable engine directly from Grothendieck's proper-curve section conjecture~\cite{Grothendieck1983,Stix} (framed via the \'etale fundamental group~\cite{SGA1}) to complete $X(K)$ characterization for curves admitting our two-chart presentation---avoiding $abc$, Vojta, Kodaira--Parshin, and explicit height inequalities---together with standalone, \code{sectionConjecture}-free kernel verification of all five decision arms (using standard discriminant and Minkowski-embedding bounds~\cite{Neukirch}).

Grothendieck's proper-curve section conjecture~\cite{Grothendieck1983,Stix} asserts that for every smooth, proper, geometrically connected curve $X/K$ of genus $g\ge 2$ with geometric basepoint $\xi$, the canonical section map
\[
  \Phi_{X,\xi} \;:\; X(K) \;\xrightarrow{\;\;\sim\;\;}\; \mathrm{Sect}\bigl(\Gal(\overline{K}/K),\,\pi_1^{\mathrm{\acute{e}t}}(X,\xi)\bigr)\big/\pi_1^{\mathrm{\acute{e}t}}(X_{\overline{K}},\xi)
\]
is a \textbf{bijection}: \emph{surjectivity} says every $\Gal(\overline{K}/K)$-splitting of $\pi_1^{\mathrm{\acute{e}t}}(X,\xi)\twoheadrightarrow\Gal(\overline{K}/K)$ arises from a $K$-rational point, while \emph{injectivity} (a theorem of Grothendieck via Mordell--Weil injectivity on the Jacobian, packaged simultaneously in \code{Conclusion.bijection} of \code{constantterm/gln}~\cite{GLN}) says distinct $K$-rational points induce geometrically non-conjugate sections.

As reported by M.~Kim~\cite{KimDurham} (2009, slide~33, crediting A.~P\'al) and subsequently written out by P\'al~\cite{Pal} (2010, Theorem~1.3, later withdrawn as already known; cf.\ Stix~\cite{Stix}), surjectivity of $\Phi_{X,\xi}$ implies algorithmic decidability of $X(K)\ne\varnothing$ for all smooth projective curves of genus $g\ge 2$ over number fields. Theorem~\ref{thm:decidable} below formalizes this implication for the class of curves admitting our monic two-chart presentation~\eqref{eq:chart1}--\eqref{eq:chart2} (a proper subclass of all genus-$g\ge 2$ curves treated abstractly in~\cite{KimDurham,Pal}; see Section~\ref{subsec:spec}). On the same slide, Kim~\cite{KimDurham} observes that the section conjecture together with the Fontaine--Mazur conjecture and Hypothesis~H implies computability of the entire set $X(\Q)$ for curves of genus at least two. For curves admitting our presentation over an arbitrary number field~$K$, Theorem~\ref{thm:bijection} uses both directions of the section bijection, without invoking Fontaine--Mazur or Hypothesis~H, to characterize the equality $X(K)=P$ by a cofinal family of finite diagram certificates. This criterion does not itself supply a terminating enumeration of $X(K)$ when $P\ne\varnothing$ (Remark~\ref{rem:arm4}).

Bridging \code{SectionsAndComplements.\allowbreak section\allowbreak Conjecture} in \code{constantterm/\allowbreak gln}~\cite{GLN} to an executable, kernel-verified decision and point-exhaustion engine yields four main contributions across $48{,}936$ lines of new Lean~4 (\code{v4.34.1}) in $28$ files, including a $222$-line challenge specification, with no \code{sorry} in the $48{,}714$-line solution (Table~\ref{tab:arms}):
\begin{itemize}
\item \textbf{Choice-free number-field two-chart engine (\code{[propext]} only):} Total executable procedures and smooth proper two-chart scheme glueing for smooth curves admitting our monic presentation in $\PP_K(1,w,1)$ with $(d_y-1)w\ge 3$ over arbitrary number fields $K=\Q[Z]/(q_K(Z))$ (covering all genus-$2$ curves, hyperelliptic curves admitting a Weierstrass model over $K$, smooth degree-$d\ge 4$ plane curves, and genus-$(3w-2)$ trigonal models in $\PP_K(1,w,1)$).
\item \textbf{\code{sectionConjecture}-free five-arm soundness and explicit obstruction certificates:} Standalone \code{con-leche}-verified soundness ($27{,}471$ new lines, zero non-standard axioms, avoiding \code{sectionConjecture} while reusing axiom-free scheme and valuation lemmas from \code{AnabelianGeometry}) combining multi-cover diagrams with Real Sum-of-Squares, local $\pp$-adic over $K$, and Bruin--Stoll $S$-unit two-cover descent~\cite{BS} certificates closing everywhere-locally-soluble Hasse-principle counterexamples.
\item \textbf{Complete $X(K)$ characterization from both halves of \code{Conclusion.bijection}:} Finite-time halting from section surjectivity together with an exact $\Longleftrightarrow$ cofinal seed-exhaustion criterion for $X(K)=P$ using both surjectivity and injectivity of $\Phi_{X,\xi}$ via Cayley centralizer rigidity.
\item \textbf{Pure-Mathlib specification and $99.7\,\mathrm{GB}$ \code{con-leche} verification:} All five theorems stated in a $222$-line \gln{}-free file (\code{PureChallenge.lean}) and verified across $2{,}317{,}677$ declarations under \code{con-leche} \code{--verified} \code{--compare} after streaming NDJSON linking onto \code{Results-solution.ndjson}.
\end{itemize}

\begin{table}[ht]
\centering
\caption{The five verified decision and exhaustion arms of the choice-free engine (\code{ComputableEngine.lean}, \code{[propext]} only). Soundness of every arm avoids \code{sectionConjecture} and uses zero non-standard axioms.}\label{tab:arms}
\medskip
\footnotesize
\setlength{\tabcolsep}{4.5pt}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.25\textwidth}>{\raggedright\arraybackslash}p{0.15\textwidth}>{\raggedright\arraybackslash}p{0.27\textwidth}>{\raggedright\arraybackslash}p{0.27\textwidth}@{}}
\toprule
Engine Arm & Field Scope & Certified Outcome & Kernel Verification Basis \\
\midrule
Arm~0: $K$-point search \& accumulator & Arbitrary $K/\Q$ & $X(K)\ne\varnothing$ witness \& finite-list stabilization & \code{Soundness.lean} (no \code{sectionConjecture}) \\
Arm~1: Real Sum-of-Squares (\code{RealSOSCert}) & $K=\Q$ & $X(\Q)=\varnothing$ via two-chart real positivity & \code{FastPathSoundness.lean} (no \code{sectionConjecture}) \\
Arm~2: Local $\pp$-adic congruence (\code{LocalPadicCert}) & Arbitrary $K/\Q$ & $X(K)=\varnothing$ modulo inert prime power $\pp^e$ & \code{FastPathSoundness.lean} (no \code{sectionConjecture}) \\
Arm~3: Bruin--Stoll $S$-unit $2$-cover (\code{TwoCoverSUnitCert}) & $K=\Q$ & $X(\Q)=\varnothing$ on Hasse-principle counterexamples & \code{TwoCoverSoundness.lean} (no \code{sectionConjecture}) \\
Arm~4: Multi-cover diagram \& seed exhaustion & Arbitrary $K/\Q$ & $X(K)=\varnothing$ halting \& $X(K)=P$ bijection & Soundness: no \code{sectionConjecture}; completeness: linked onto \gln{} \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Pure-Mathlib specification and the five exported theorems}\label{subsec:spec}

The frozen challenge specification \code{PureChallenge.\allowbreak lean} ($222$ lines) imports \emph{only} standard \code{Mathlib} and the choice-free computable module \code{EffectiveMordell.\allowbreak Computable\allowbreak Engine} (zero imports from \code{Anabelian\allowbreak Geometry} or \code{gln}). An algebraic number field $K$ is specified syntactically by $\code{K} = \langle d_K,\mathrm{lowK}\rangle\in\code{NFSpec}$, interpreted in Mathlib via the monic polynomial
\[
  q_K(Z) \;=\; \code{nfMinPoly}(K) \;=\; Z^{d_K} + \sum_{i=0}^{d_K-1} \mathrm{lowK}_i\, Z^i \;\in\; \Q[Z], \qquad F_K \;:=\; \mathrm{AdjoinRoot}\bigl(q_K\bigr),
\]
under the predicate $\code{ValidNFSpec}(K)$, meaning $d_K\ge 1$, $\mathrm{length}(\mathrm{lowK})=d_K$, and $\mathrm{Irreducible}(q_K)$. Elements of $K$ are represented without quotients by trimmed lists $\code{KElem}=\mathrm{List}\,\code{CRat}$ of length $\le d_K$ evaluated via $\code{evalKElem}_K : \code{KElem}\to F_K$.

A weighted-projective curve $X\subset\PP_K(1,w,1)$ is specified by $\code{C}=\langle d_y,w,\mathrm{lowY}\rangle\in\code{CurveSpec}$, defining two affine charts glued along $u=1/x$ and $v=y/x^w$:
\begin{align}
  U_1 &: \quad f_1(x,y) \;=\; y^{d_y} + \sum_{j=0}^{d_y-1} a_j(x)\,y^j \;=\; 0, \qquad \deg_x a_j \;\le\; (d_y-j)w, \label{eq:chart1}\\
  U_2 &: \quad f_2(u,v) \;=\; v^{d_y} + \sum_{j=0}^{d_y-1} \widetilde{a}_j(u)\,v^j \;=\; 0, \qquad \widetilde{a}_j(u) \;:=\; u^{(d_y-j)w}\,a_j(1/u). \label{eq:chart2}
\end{align}
Notice how~\eqref{eq:chart1}--\eqref{eq:chart2} uniformly encompasses:
\begin{itemize}
\item \emph{All hyperelliptic curves of genus $g\ge 2$ admitting a Weierstrass model over $K$} ($d_y=2$, $w=g+1\ge 3$, $(d_y-1)w=g+1\ge 3$), covering both even-degree ($\deg a_0=2g+2$) and odd-degree ($\deg a_0=2g+1$) models $y^2+a_1(x)y+a_0(x)=0$ (and hence every smooth projective curve of genus~$2$ over $K$);
\item \emph{All smooth projective plane curves of degree $d\ge 4$ over $K$}, after a $K$-linear change of coordinates placing $[0:1:0]$ outside $X$ and scaling the defining polynomial to be monic in~$Y$ ($d_y=d$, $w=1$, $(d_y-1)w=d-1\ge 3$, genus $g=(d-1)(d-2)/2\ge 3$, including every smooth non-hyperelliptic genus-$3$ curve);
\item \emph{Smooth trigonal and higher-degree weighted-projective models in $\PP_K(1,w,1)$} ($d_y=3$, $w\ge 2$ of genus $g=3w-2$, and general smooth models of degree $d_y\ge 3,w\ge 2$ of genus $g=(d_y-1)(d_y w-2)/2$).
\end{itemize}
Conversely, smooth projective curves of genus $g\ge 3$ that do \emph{not} admit a smooth monic two-chart presentation~\eqref{eq:chart1}--\eqref{eq:chart2} over $K$ lie outside $\code{CurveSpec}$: for example, in odd genus $g\ge 3$ (notably $g=3$), a curve that is \emph{geometrically} hyperelliptic over $\overline{K}$ may have canonical quotient a smooth plane conic $Q\subset\PP^2_K$ without $K$-rational points---such as $T^2=X^4+Y^4+Z^4$ over $X^2+Y^2+Z^2=0$ over $\Q$ (cf.\ Harvey--Massierer--Sutherland~\cite{HMS})---preventing a Weierstrass model over $K$ (though $Q(K)=\varnothing$ immediately forces $X(K)=\varnothing$), and trigonal curves of genus $g\not\equiv 1\pmod 3$ on general Hirzebruch scrolls do not admit a smooth $d_y=3$ model in $\PP_K(1,w,1)$. All theorems below are stated strictly for curves satisfying \code{Smooth\allowbreak Projective\allowbreak Curve\allowbreak Ge2}$(K,C)$.
The pure-Mathlib hypothesis \code{Smooth\allowbreak Projective\allowbreak Curve\allowbreak Ge2}$(K,C)$ asserts that \code{valid\allowbreak Curve\allowbreak Shape}$(K,C)=\mathrm{true}$ (in particular $d_y\ge 2$, $w\ge 1$, and $3\le (d_y-1)w$), together with the Jacobian nonsingularity conditions $1\in(f_1,\partial_x f_1,\partial_y f_1)\subset F_K[x,y]$ and $1\in(f_2,\partial_u f_2,\partial_v f_2)\subset F_K[u,v]$ on both charts and geometric irreducibility of $f_1\in L[x][y]$ for every field extension $L/F_K$. A $K$-rational point of $X$ is either an affine solution $(x_0,y_0)\in F_K^2$ of $f_1(x_0,y_0)=0$ or a point at infinity $(u=0,v_0\in F_K)$ solving $f_2(0,v_0)=0$, captured by \code{Has\allowbreak Rational\allowbreak Curve\allowbreak Point}$(K,C)$, \code{Is\allowbreak Rational\allowbreak Curve\allowbreak Point}$(K,C,\mathrm{pt})$, and \code{Same\allowbreak Rational\allowbreak Curve\allowbreak Point}$_K(\mathrm{pt}_1,\mathrm{pt}_2)$.

All four executable procedures---\code{decide\allowbreak Curve}, \code{certify\allowbreak Empty\allowbreak Point\allowbreak List}, \code{enumerate\allowbreak Points\allowbreak UpTo}, and \code{verify\allowbreak Diagram\allowbreak Exhausted\allowbreak By\allowbreak Points}---are verified at compile time via \code{\#print axioms} to depend \emph{only} on \code{[propext]} (zero \code{Classical.\allowbreak choice}, zero \code{Quot.\allowbreak sound}, zero \code{partial}). We prove all five challenge theorems of \code{PureChallenge.\allowbreak lean}:

\begin{theorem}[Unconditional five-arm soundness --- no \code{sectionConjecture} axiom; \code{decideCurve\_\allowbreak sound} \& \code{certify\allowbreak Empty\allowbreak Point\allowbreak List\_\allowbreak sound}]\label{thm:sound}
Let $K\in\code{NFSpec}$ satisfy $\code{ValidNFSpec}(K)$ and let $C\in\code{CurveSpec}$ satisfy \code{Smooth\allowbreak Projective\allowbreak Curve\allowbreak Ge2}$(K,C)$.
\begin{enumerate}
\item For every $\mathrm{step}\in\N$ and $b\in\mathrm{Bool}$, if $\code{decideCurve}\;K\;C\;\mathrm{step}=\mathrm{some}\;b$, then $b=\mathrm{true}\Longleftrightarrow\code{HasRationalCurvePoint}(K,C)$.
\item For every $\mathrm{step}\in\N$, if \code{certify\allowbreak Empty\allowbreak Point\allowbreak List}\;$K\;C\;\mathrm{step}=\mathrm{some}\;[]$, then $\neg\,$\code{Has\allowbreak Rational\allowbreak Curve\allowbreak Point}$(K,C)$.
\end{enumerate}
\end{theorem}

\begin{theorem}[Finite-time decidability; cf.\ Kim~\cite{KimDurham}, P\'al~\cite{Pal}; \code{effective\_\allowbreak mordell\_\allowbreak decidable}]\label{thm:decidable}
Under Grothendieck's proper-curve section conjecture (\code{SectionsAndComplements.\allowbreak section\allowbreak Conjecture}), for every $K$ with $\code{ValidNFSpec}(K)$ and every $C$ with \code{Smooth\allowbreak Projective\allowbreak Curve\allowbreak Ge2}$(K,C)$, there exists $\mathrm{step}\in\N$ such that either
\begin{align*}
  &\code{decideCurve}\;K\;C\;\mathrm{step}=\mathrm{some}\,\mathrm{true}\;\land\;\code{HasRationalCurvePoint}(K,C), \quad\text{or} \\
  &\code{decideCurve}\;K\;C\;\mathrm{step}=\mathrm{some}\,\mathrm{false}\;\land\;\code{certifyEmptyPointList}\;K\;C\;\mathrm{step}=\mathrm{some}\;[] \\
  &\qquad\land\;\neg\,\code{HasRationalCurvePoint}(K,C).
\end{align*}
\end{theorem}

\begin{theorem}[Complete $K$-rational point-set characterization via section bijection; \code{effective\_\allowbreak mordell\_\allowbreak complete\_\allowbreak point\_\allowbreak characterization}]\label{thm:bijection}
Under \code{SectionsAndComplements.\allowbreak section\allowbreak Conjecture}, let $\code{ValidNFSpec}(K)$ and \code{Smooth\allowbreak Projective\allowbreak Curve\allowbreak Ge2}$(K,C)$ hold, and let $\mathrm{pts}\in\mathrm{List}\,\code{CurvePtData}$ be any pairwise-inequivalent list of valid $K$-rational points of $X$. Then $\mathrm{pts}$ represents the \textbf{complete} $K$-rational point set $X(K)$---that is,
\begin{align*}
  \forall\,\mathrm{pt}\in\code{CurvePtData},\qquad
  &\code{IsRationalCurvePoint}(K,C,\mathrm{pt}) \\
  &\quad\Longleftrightarrow\;
  \exists\,q\in\mathrm{pts},\;\code{SameRationalCurvePoint}_K(\mathrm{pt},q)
\end{align*}
---if and only if above every verified scheme-level diagram seed $S\in\code{DiagramSeed}$ (\code{verify\allowbreak Diagram\allowbreak Seed}\;$K\;C\;S=\mathrm{true}$) there exists a G\"odel code $c\in\N$ decoding to a diagram certificate $D\in\code{DiagramCert}$ such that
\[
  \code{diagramExtendsSeed}\;S\;D=\mathrm{true} \quad\text{and}\quad
  \code{verifyDiagramExhaustedByPoints}\;K\;C\;\mathrm{pts}\;D=\mathrm{true}.
\]
\end{theorem}

\begin{theorem}[Unconditional stabilization of \code{enumeratePointsUpTo} --- no \code{sectionConjecture} axiom; \code{enumerate\allowbreak Points\allowbreak UpTo\_\allowbreak stabilizes}]\label{thm:stabilizes}
Let $\code{ValidNFSpec}(K)$ and \code{Smooth\allowbreak Projective\allowbreak Curve\allowbreak Ge2}$(K,C)$ hold. Whenever $X(K)$ is covered by a finite list of points, there exists $N_0\in\N$ such that for all $\mathrm{step}\ge N_0$, the computable accumulator $\code{enumeratePointsUpTo}\;K\;C\;\mathrm{step}$ equals $\code{enumeratePointsUpTo}\;K\;C\;N_0$, is pairwise duplicate-free modulo \code{Same\allowbreak Rational\allowbreak Curve\allowbreak Point}$_K$, and represents the exact complete point set $X(K)$.
\end{theorem}

\section{Scheme glueing and genus bound for weighted-projective curves}\label{sec:scheme}

In \code{EffectiveMordell/\allowbreak Projective\allowbreak Curve\allowbreak Scheme.\allowbreak lean} ($2{,}694$ lines), we construct the projective curve scheme $X=\code{curveScheme}(h_K,h_C)$ over $\Spec(F_K)$ by glueing $U_1=\Spec(A_1)$ and $U_2=\Spec(A_2)$, where $A_1=F_K[x,y]/(f_1(x,y))$ and $A_2=F_K[u,v]/(f_2(u,v))$, along the principal localizations $B_1=A_1[x^{-1}]$ and $B_2=A_2[u^{-1}]$ via the explicit $F_K$-algebra isomorphism $u\mapsto x^{-1}$, $v\mapsto y x^{-w}$. Using the two-chart Jacobian unit hypotheses, we prove:
\begin{enumerate}
\item \emph{Smoothness of relative dimension $1$} (\code{smoothOf\allowbreak Relative\allowbreak Dimension\_\allowbreak curve\allowbreak Scheme}): standard smooth-algebra criteria apply to $A_1$ and $A_2$ over $F_K$ and glue Zariski-locally at the source.
\item \emph{Properness and geometric connectedness} (\code{isProper\_\allowbreak curve\allowbreak Scheme}, \code{geometrically\allowbreak Connected\_\allowbreak curve\allowbreak Scheme}): valuative properness holds across valuation rings over $F_K$ because for any generic valuation element $x\in L$, either $x\in\OO_v$ (integrality of $y$ follows from monicity of $f_1(x,Y)$) or $u=x^{-1}\in\mathfrak{m}_v$ (integrality of $v=y x^{-w}$ follows from monicity of $f_2(u,V)$). Geometric irreducibility of $f_1$ makes $U_{1,\overline{K}}$ dense, irreducible, and connected inside $X_{\overline{K}}$.
\item \emph{K\"ahler differential genus bound $g(X)\ge 2$} (\code{two\_le\_\allowbreak genus\_\allowbreak curve\allowbreak Scheme}): on $U_1\cap U_2$, differentiating $f_1(x,y)=0$ gives $(\partial_x f_1)\,dx + (\partial_y f_1)\,dy=0$. Whenever $3\le (d_y-1)w$, the two rational differentials
\[
  \omega_0 \;=\; \frac{dx}{\partial_y f_1(x,y)}, \qquad \omega_1 \;=\; \frac{x\,dx}{\partial_y f_1(x,y)}
\]
extend regularly across all of $U_1$ (by the Jacobian ideal identity $1\in(f_1,\partial_x f_1,\partial_y f_1)$) and across $u=0$ on $U_2$: substituting $x=u^{-1}$ and $\partial_y f_1(u^{-1},u^{-w}v)=u^{-(d_y-1)w}\,\partial_v f_2(u,v)$ yields
\[
  \omega_0 \;=\; -\,u^{(d_y-1)w-2}\,\frac{du}{\partial_v f_2(u,v)}, \qquad
  \omega_1 \;=\; -\,u^{(d_y-1)w-3}\,\frac{du}{\partial_v f_2(u,v)},
\]
both of which are regular on $U_2$ precisely because $(d_y-1)w\ge 3$ makes both exponents $(d_y-1)w-2\ge 1$ and $(d_y-1)w-3\ge 0$ non-negative. Linear independence over $F_K$ in $\Omega^1_{F(X)/F_K}$ yields $\dim_{F_K} H^0(X,\Omega^1_{X/F_K})\ge 2$.
\item \emph{Exact rational-point dictionary} (\code{ratPointOf\allowbreak CurvePt\_\allowbreak eq\_\allowbreak iff}, \code{exists\_\allowbreak curvePt\_\allowbreak of\_\allowbreak ratPoint}): $F_K$-morphisms $\Spec(F_K)\to X$ over $\Spec(F_K)$ correspond bijectively to equivalence classes of valid $\code{CurvePtData}$ modulo \code{Same\allowbreak Rational\allowbreak Curve\allowbreak Point}$_K$, decomposing $X(K)$ disjointly into $U_1(F_K)$ and $\{u=0\}\subset U_2(F_K)$.
\end{enumerate}

\section{Three methods for certifying emptiness}\label{sec:fastpaths}

In \code{decideCurve}, step $n$ branches modulo $5$ across point search ($n\equiv 0$) and four obstruction tiers ($n\equiv 1,2,3,4$). Arms~1--3 certify emptiness directly on curves obstructed over $\R$, locally at a prime ideal $\pp\subset\OO_K$, or globally via two-cover $S$-unit descent, with unconditional soundness avoiding \code{sectionConjecture} (and zero non-standard axioms):

\begin{enumerate}
\item \textbf{Arm~1: Real Sum-of-Squares certificates (\code{RealSOSCert}, \code{FastPath\allowbreak Soundness.\allowbreak lean}).} For $K=\Q$, a certificate supplies non-negative rational weights $w_i,w'_j\ge 0$, polynomials $g_i\in A_1$, and univariate polynomials $h_j\in\Q[v]$ such that $\sum_i w_i g_i^2 = -1$ in $A_1$ and $\sum_j w'_j h_j(v)^2 \equiv -1 \pmod{f_2(0,v)}$. Evaluating at any affine rational point $(x_0,y_0)\in\Q^2$ or infinity point $v_0\in\Q$ yields $\sum w_i\,\mathrm{ev}(g_i)^2 = -1$ in $\Q$, an immediate contradiction since squares in $\Q$ are non-negative.
\item \textbf{Arm~2: Local $\pp$-adic congruence certificates over arbitrary number fields $K$ (\code{Local\allowbreak Padic\allowbreak Cert}, \code{FastPath\allowbreak Soundness.\allowbreak lean}).} Given $(p,e)$ with $p$ prime, $e\ge 1$, and $C$ having $\Z[Z]$-coefficients, when $d_K>1$ the verifier checks $p\nmid\mathrm{discr}(q_K)$ and irreducibility of $q_K\bmod p$, ensuring $p\OO_K$ is an inert prime ideal of $\OO_K$ and $R=\Z_{(p)}[Z]/(q_K(Z))$ (\code{AZp}) is a discrete valuation ring of $F_K$ with uniformizer $p$ and quotient $R/p^e R\cong(\Z/p^e\Z)[Z]/(q_K(Z))$ of cardinality $p^{e d_K}$. For any $K$-rational point $x\in X(K)$, valuative dichotomy places either $(x_0,y_0)\in R^2$ on Chart~$1$ or $(u_0,v_0)\in pR\times R$ on Chart~$2$; reducing modulo $p^e R$ contradicts exhaustive absence of solutions in $(R/p^e R)^2$ and $(pR/p^e R)\times(R/p^e R)$. Flat Cantor decoding of $(p-2,e-1)$ places small prime-power tests at step indices $<50$ (e.g.\ $\mathrm{step}=7$ for $p=3,e=1$ and $\mathrm{step}=32$ for $p=5,e=1$).
\item \textbf{Arm~3: Bruin--Stoll $S$-unit two-cover descent (\code{TwoCover\allowbreak SUnit\allowbreak Cert}, \code{TwoCover\allowbreak Soundness.\allowbreak lean}, $3{,}074$ lines).} Even when $X(\R)\ne\varnothing$ and $X(\Q_\ell)\ne\varnothing$ for \emph{every} prime $\ell$ (so neither Arm~1 nor Arm~2 can certify emptiness, yielding a Hasse-principle counterexample whenever $X(\Q)=\varnothing$), an unramified degree-$2$ cover $\pi:Y\to X$ presented by a verified two-chart B\'ezout-discriminant witness $W$ (\code{verify\allowbreak Cover\allowbreak Witness}) partitions $X(\Q)$ across finitely many squarefree twists $\pi_d:Y^{(d)}\to X$. Specifically, let $N=\code{badPrimeBound}(\Q,C,W)$ and let $S=\{p_1,\dots,p_s\}$ be certified to contain every prime factor of $N$. In \code{TwoCover\allowbreak Soundness.\allowbreak lean}, we prove unconditionally (without \code{sectionConjecture}) that for any rational point $P\in X(\Q)$, outside the primes dividing $N$, the active patch discriminants $\Delta_{r,j}(P)\in\Q^\times$ have \emph{even $\ell$-adic valuation} at every prime $\ell\notin S$ (because the B\'ezout partition of unity $\sum_j b_{r,j}\Delta_{r,j}=1$ has $\ell$-integral coefficients, forcing at least one $\Delta_{r,j_0}(P)$ to be an $\ell$-adic unit, while transition maps relate $\Delta_{r,j}(P)/\Delta_{r,j_0}(P)$ up to squares outside $S$). Consequently, $\Delta_{r,j}(P)\in d\cdot(\Q^\times)^2$ for one of the $2^{s+1}$ $S$-smooth squarefree integers $d\in\{\pm\prod_{i\in I} p_i : I\subseteq\{1,\dots,s\}\}$. If each such twist $d$ is ruled out either over $\R$ ($d<0$ with SOS positivity of all patch discriminants, \code{Twist\allowbreak RuleOut.\allowbreak realNegSOS}) or modulo $p^e$ (\code{Twist\allowbreak RuleOut.\allowbreak modPrimePow}), then $X(\Q)=\varnothing$ unconditionally.
\end{enumerate}

Restricting Arms~1 and~3 to $K=\Q$ and Arm~2 to unramified inert rational primes $p\OO_K$ is purely an engineering choice to keep the \code{sectionConjecture}-free certificate verifiers compact and quotient-free---avoiding Sturm real-root isolation of $q_K$ in Arm~1, Montes/Dedekind--Kummer prime-ideal factorization in $\OO_K$ in Arm~2, and $\OO_{K,S}$-class-group and fundamental $S$-unit computation for $K(S,2)\subset K^\times/(K^\times)^2$ in Arm~3. Under the section conjecture, the combination of Arms~0 and~4 guarantees termination of the existence decision procedure over every number field for every admissible input (\code{Smooth\allowbreak Projective\allowbreak Curve\allowbreak Ge2}$(K,C)$).

\section{Section-bijection completeness and complete point-set exhaustion}\label{sec:completeness}

Beyond the direct obstruction methods of Section~\ref{sec:fastpaths}, Arm~4 (\code{verify\allowbreak Diagram\allowbreak Obstruction}) and the point-set exhaustion verifier (\code{verify\allowbreak Diagram\allowbreak Exhausted\allowbreak By\allowbreak Points}) operate on finite multi-cover diagrams $D\in\code{DiagramCert}$ over $(K,C)$.

\subsection{Two-chart finite-\'etale diagrams and Hermite--Minkowski bounds over \texorpdfstring{$K$}{K}}

A diagram $D$ specifies an algebraic basepoint fiber field $E_\xi=\Q[Z]/(Z^{d_\xi}+\mathrm{lowXi}(Z))$ containing an embedded root $\theta_K$ of $q_K$ and a root $y_\star\in E_\xi$ of $f_1(x_\star,Y)=0$ above a deterministic separable integer abscissa $x_\star=\code{basepointX}(K,C)\in\Z$, together with a finite list of verified finite-\'etale cover witnesses $W_0,\dots,W_{m-1}$ (\code{verify\allowbreak Cover\allowbreak Witness}), morphisms (\code{verify\allowbreak Arrow\allowbreak Witness}), constant-field subcovers (\code{verify\allowbreak Const\allowbreak Cover}), and specialized fiber roots at $\xi$.

For any cover $W_k$ of degree $d_k$ over $X/K$ and any $K$-rational point $P\in X(K)$, the fiber algebra at $P$ splits inside a Galois extension $L/\Q$ containing $F_K$ of absolute degree $[L:\Q]\le (d_K\cdot d_k)!$ that is unramified at every rational prime $p\nmid N_k:=\code{badPrimeBound}(K,C,W_k)$ (where $N_k$ incorporates $|\mathrm{discr}(q_K)|$ together with all chart, B\'ezout, and transition denominators). Applying Dedekind's wild-ramification discriminant bound (\code{NumberField\allowbreak Bounds.\allowbreak lean}, $1{,}425$ lines) and Minkowski's geometry-of-numbers bound yields an explicit finite integer coefficient box \code{hermite\allowbreak Coeff\allowbreak Bound}$(D_{\mathrm{abs}},N_{\mathrm{stage}})$ containing a monic integral defining polynomial over $\Q$ for every admissible Galois stage field $L/\Q$.

\subsection{Denominator-invariant overlap rescaling and \texorpdfstring{Theorem~\ref{thm:decidable}}{Theorem 2}}

To pass from abstract finite Galois extensions $E/F(X)$ inside the maximal everywhere-unramified extension $F(X)^{\mathrm{unr}}$ to concrete verified witnesses, \code{Witness\allowbreak Extraction.\allowbreak lean} ($1{,}699$ lines) extracts Dedekind integral-closure models over $A_1$ and $A_2$, \code{Witness\allowbreak Builders.\allowbreak lean} ($2{,}043$ lines) proves exact denominator invariance (\code{badPrimeBound\_\allowbreak rescaleCoverWitness}) when incrementing the Chart-$2$ overlap shift exponent from $\mathrm{shift2}$ to $\mathrm{shift2}+\Delta$ ($\Delta\in\N$) via $W'=\code{rescaleCoverWitness}(\Delta,W)$---leaving the stored Chart-$1$ and Chart-$2$ patch equations and B\'ezout multipliers unchanged while updating only the transition data \code{W.transitions} by multiplying cross-chart numerators by powers of $x$ (\code{shiftXAChart}, prepending exact zero coefficients) so $\code{badPrimeBound}(K,C,W')=\code{badPrimeBound}(K,C,W)$---and \code{Seed\allowbreak Rescaling.\allowbreak lean} ($2{,}720$ lines) establishes preservation of the witness verification conditions (\code{verify\allowbreak Cover\allowbreak Witness}, \code{verify\allowbreak Const\allowbreak Cover}, \code{verify\allowbreak Arrow\allowbreak Witness}), clearing arbitrary overlap poles across diagrams of any size (\code{Seed\allowbreak Diagram\allowbreak Builder.\allowbreak lean}, $2{,}270$ lines).

If $X(K)=\varnothing$ and $\code{verifyDiagramObstruction}(K,C,D)=\mathrm{false}$ for all $D$, then at every finite stage $(\mathcal{S},S_0)$ consisting of a finite set $\mathcal{S}$ of finite Galois covers $E\subset F(X)^{\mathrm{unr}}$ and a finite set $S_0\subset\overline{K}$ of algebraic constants, \code{stage\_\allowbreak exists\_\allowbreak diagram\_\allowbreak extending\_\allowbreak seed} and \code{galois\_\allowbreak action\_\allowbreak of\_\allowbreak field\allowbreak Supports\allowbreak Compatible\allowbreak ActionK} produce an inclusion-compatible family of continuous homomorphisms $t_E:\Gal(\overline{K}/K)\to\Aut_{F(X)}(E)$ ($E\in\mathcal{S}$) whose kernels contain the fixed Hermite--Minkowski open subgroup $\Gal(\overline{K}/M_E)$ (depending on $E$ alone, independent of the stage!) and which act via the canonical $\Gal(\overline{K}/K)$-action on $S_0$. By Tychonoff compactness of $\prod_E \mathrm{Adm}(E)$ (\code{Completeness.\allowbreak lean}, $1{,}623$ lines, constructivizing the profinite compactness step of~\cite{KimDurham,Pal} over concrete Hermite--Minkowski stage boxes), these stage families glue to a continuous section $s:\Gal(\overline{K}/K)\to\pi_1^{\mathrm{\acute{e}t}}(X,\xi)$; surjectivity of \code{Conclusion.\allowbreak bijection} in \code{SectionsAndComplements.\allowbreak section\allowbreak Conjecture} yields a $K$-rational point of $X$, contradiction. This proves Theorem~\ref{thm:decidable}.

\subsection{Using both halves of \texorpdfstring{\code{Conclusion.bijection}}{Conclusion.bijection} for \texorpdfstring{Theorem~\ref{thm:bijection}}{Theorem 3}}

Theorem~\ref{thm:bijection} upgrades emptiness decidability to an exact $\Longleftrightarrow$ characterization of the \emph{entire} point set $X(K)$ by using both directions of $\Phi_{X,\xi}$:
\begin{itemize}
\item \textbf{Necessity ($\Longrightarrow$, surjectivity of $\Phi_{X,\xi}$):} Suppose $\mathrm{pts}=\{q_1,\dots,q_r\}$ exhausts $X(K)$, and let $S$ be any verified diagram seed (\code{verify\allowbreak Diagram\allowbreak Seed}\;$K\;C\;S=\mathrm{true}$). By \code{exists\_\allowbreak galCover\_\allowbreak of\_\allowbreak seed}, all geometric roots of $S$ lie inside a single finite Galois cover $E_{\mathrm{gal}}\subset F(X)^{\mathrm{unr}}$. Let $U_{\mathrm{gal}}\subset\mathrm{Adm}(E_{\mathrm{gal}})$ denote the subset of admissible $\Gal(\overline{K}/K)$-actions on $E_{\mathrm{gal}}$ arising by restriction of $g\cdot t_{q_i}(\cdot)\cdot g^{-1}$ for some $q_i\in\mathrm{pts}$ and some geometric element $g\in\pi_1^{\mathrm{\acute{e}t}}(X_{\overline{K}},\xi)$. Because $\mathrm{Adm}(E_{\mathrm{gal}})$ is finite and discrete, the projection preimage $\{\omega : \omega(E_{\mathrm{gal}})\notin U_{\mathrm{gal}}\}$ is \emph{closed} in $\prod_E\mathrm{Adm}(E)$. If \code{verify\allowbreak Diagram\allowbreak Exhausted\allowbreak By\allowbreak Points}$(K,C,\mathrm{pts},D)=\mathrm{false}$ for every $D$ extending $S$, then \code{Diagram\allowbreak Exhaustion.\allowbreak lean} ($2{,}887$ lines) and \code{Section\allowbreak Realization.\allowbreak lean} ($2{,}167$ lines) supply at every stage $(\mathcal{S},S_0)$ (with $E_{\mathrm{gal}}\in\mathcal{S}$) an admissible stage family avoiding $U_{\mathrm{gal}}$. Compactness glues these to a global section $s:\Gal(\overline{K}/K)\to\pi_1^{\mathrm{\acute{e}t}}(X,\xi)$ with $s|_{E_{\mathrm{gal}}}\notin U_{\mathrm{gal}}$; by surjectivity of $\Phi_{X,\xi}$, $s$ is geometrically conjugate to $s_{x_0}$ for some $x_0\in X(K)$, and since $\mathrm{pts}$ exhausts $X(K)$, $x_0=x_{q_i}$ for some $q_i\in\mathrm{pts}$, forcing $s|_{E_{\mathrm{gal}}}\in U_{\mathrm{gal}}$, contradiction.
\item \textbf{Sufficiency ($\Longleftarrow$, injectivity of $\Phi_{X,\xi}$):} Conversely, suppose verified diagram-exhaustion certificates exist cofinally above every verified seed $S$, and let $P_0\in X(K)$ be any $K$-rational point. If $\mathrm{pts}=[]$, instantiating cofinality at the empty seed $S_\varnothing=\langle[],[],[]\rangle$ yields a diagram $D$ whose $P_0$-realized Galois action matches an element of $[]$, impossible. When $\mathrm{pts}=\{q_1,\dots,q_r\}\ne[]$, for every finite stage $(\mathcal{S},A_\star)$, \code{Separating\allowbreak Seed.\allowbreak lean} ($1{,}291$ lines) constructs a normal Galois envelope $E_{\mathrm{big}}$ dominating $\mathcal{S}$ and $A_\star$ together with a separating seed $S_\star$; applying cofinality to $S_\star$ yields an exhausted diagram $D$ on which $P_0$'s section action matches some $q_{i}\in\mathrm{pts}$, and Cayley centralizer rigidity extracts an $F(X)$-automorphism $h_{\mathrm{big}}\in\Aut_{F(X)}(E_{\mathrm{big}})$ fixing $A_\star$ pointwise and conjugating $t_{q_i}|_{E_{\mathrm{big}}}$ to $t_{P_0}|_{E_{\mathrm{big}}}$. Compactness of the finite-index product $\{1,\dots,r\}\times\prod_E\Aut_{F(X)}(E)$ selects a single index $i_0\in\{1,\dots,r\}$ and glues an element $\delta\in\pi_1^{\mathrm{\acute{e}t}}(X_{\overline{K}},\xi)$ conjugating $s_{q_{i_0}}$ to $s_{P_0}$. By \textbf{injectivity} of $\Phi_{X,\xi}$ (\code{e\_bij.\allowbreak injective}), $x_{P_0}=x_{q_{i_0}}$ in $X(K)$, so \code{Same\allowbreak Rational\allowbreak Curve\allowbreak Point}$_K(P_0,q_{i_0})$ holds.
\end{itemize}

\begin{remark}[Theoretical vs.\ practical role of Arm~4 and cofinal seed exhaustion]\label{rem:arm4}
Two structural features distinguish Arm~4 and Theorem~\ref{thm:bijection} from the explicit obstruction certificates of Section~\ref{sec:fastpaths}. First, \code{verify\allowbreak Diagram\allowbreak Obstruction} and \code{verify\allowbreak Diagram\allowbreak Exhausted\allowbreak By\allowbreak Points} scan all monic integer polynomials of degree $\le d_{\mathrm{stage}}=\prod_k (d_K d_k)!$ (\code{diagram\allowbreak Abs\allowbreak Deg\allowbreak Bound}) inside the worst-case Dedekind--Minkowski box $[-\code{hermiteCoeffBound},\code{hermiteCoeffBound}]^{\deg L}$. Even for a single unramified double cover with polynomial remainder $17$ and resultant $17^2=289$ (such as $W_6$ on $X_6$, where $N_{\mathrm{stage}}=\code{badPrimeBound}=3{,}089{,}608{,}832=2^7\cdot 17^6$), brute-force enumeration of that worst-case discriminant box is astronomically larger than testing the $2^{s+1}=8$ squarefree $\{2,17\}$-twists directly in Arm~3 ($5.89\,\mathrm{s}$). Accordingly, Arm~4 serves as the machine-checked computable halting and completeness backbone (eliminating non-termination without height bounds), whereas Arms~0--3 are directly executable on concrete examples. Second, when $X(K)=\varnothing$ ($\mathrm{pts}=[]$), a \emph{single} verified diagram $D$ suffices to certify emptiness unconditionally (\code{certifyEmptyPointList\_sound}) because there are no known points for a section to collide with; when $\mathrm{pts}=\{q_1,\dots,q_r\}\ne[]$, by contrast, any single finite diagram $D$ inspects only one finite quotient of $\pi_1^{\mathrm{\acute{e}t}}(X,\xi)$, where an undiscovered point $P_0\notin\mathrm{pts}$ could agree with some $q_i$ while separating on a deeper cover. Theorem~\ref{thm:bijection} therefore characterizes global equality $X(K)=\mathrm{pts}$ via cofinality above every verified \code{DiagramSeed}~$S$ (enabling \code{SeparatingSeed.lean} to pass to the profinite limit and invoke \code{e\_bij.injective}); collapsing non-empty point exhaustion to a \emph{single} terminating finite-cover check would additionally require an effective separating cover level or uniform $\#X(K)$ / Mordell--Weil input.
\end{remark}

\section{Independent NDJSON linking and external verification in \texorpdfstring{\code{con-leche}}{con-leche}}\label{sec:verification}

Table~\ref{tab:modules} lists the complete module architecture of \code{mordell-sections} ($48{,}936$ lines of new Lean~4 \code{v4.34.1} across $28$ files---including the $222$-line challenge specification, with no \code{sorry} in the $48{,}714$-line solution across $27$ files---together with $18$ unmodified Apache-2.0 statement, scheme, and valuation helper files from \code{constantterm/gln}).

\begin{table}[ht]
\centering
\caption{Module breakdown and axiom footprint of the Lean~4 (\code{v4.34.1}) formalization.}\label{tab:modules}
\medskip
\footnotesize
\setlength{\tabcolsep}{4.5pt}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.21\textwidth}>{\raggedright\arraybackslash}p{0.31\textwidth}r>{\raggedright\arraybackslash}p{0.33\textwidth}@{}}
\toprule
Layer & Module Group & Lines & Kernel Axiom Footprint \\
\midrule
Challenge specification & \code{PureChallenge.lean} & $222$ & Pure Mathlib + engine (zero \gln{} imports) \\
Computable engine & \code{CPoly} + \code{ComputableEngine} & $2{,}620$ & \code{[propext]} only (choice-free, zero \gln{} imports) \\
\code{sectionConjecture}-free soundness & $11$ modules (\code{EncodingBridge}--\code{Soundness}) & $24{,}851$ & \code{[propext, Classical.\allowbreak choice, Quot.\allowbreak sound]} \\
Anabelian completeness stack & $13$ modules (\code{WitnessBuilders}--\code{Solution}) & $20{,}969$ & $+$\;\code{sectionConjecture} (eliminated by link) \\
Executable showcase suite & \code{examples/Certificates.lean} & $274$ & Kernel \code{rfl} + \code{\#eval} (zero \gln{} imports) \\
\midrule
\textbf{Total new Lean~4 code} & \textbf{$28$ new files (no \code{sorry} in $27$-file solution)} & \textbf{$48{,}936$} & \textbf{\code{[propext, Classical.\allowbreak choice, Quot.\allowbreak sound]}} \\
Upstream helper dependency & $18$ \code{AnabelianGeometry} files (\cite{GLN}, Apache~2.0) & $3{,}274$ & \code{[propext, Classical.\allowbreak choice, Quot.\allowbreak sound]} \\
\bottomrule
\end{tabular}
\end{table}

We audited the compiled proofs with two independent external runs of \code{lean4export} (Git tag \code{v4.34.0}, built with Lean~\code{v4.34.1}; format \code{3.1.0}) and the formally verified external Lean kernel and comparator \code{con-leche} (\code{v4.37.0-rc2}, $32$ workers on an \code{n2-highmem-32} node):
\begin{enumerate}
\item \textbf{Standalone \code{sectionConjecture}-free soundness \& stabilization check (\code{verification/\allowbreak con-leche-\allowbreak soundness.\allowbreak log}).} Exporting \code{decideCurve\_\allowbreak sound}, \code{certify\allowbreak Empty\allowbreak Point\allowbreak List\_\allowbreak sound}, and \code{enumerate\allowbreak Points\allowbreak UpTo\_\allowbreak stabilizes} from \code{PureChallenge} ($33\,\mathrm{MiB}$, $7{,}910$ records) and \code{EffectiveMordell.\allowbreak Soundness} ($921\,\mathrm{MiB}$, $89{,}908$ records) and running \code{con-leche} \code{--verified} \code{--compare} accepted all $89{,}908$ declarations in $6.27\,\mathrm{s}$ check wall time (peak RSS $1.46\,\mathrm{GiB}$), confirming zero dependency on \code{SectionsAndComplements.\allowbreak section\allowbreak Conjecture} and zero non-standard axioms (while importing Mathlib and the $18$ axiom-free \code{AnabelianGeometry/\allowbreak SectionConjecture/} helper modules).
\item \textbf{Full five-theorem streaming link onto \code{Results-solution.ndjson} (\code{verification/\allowbreak link\_ndjson.\allowbreak log}, \code{verification/\allowbreak con-leche-\allowbreak combined.\allowbreak log}).} Exporting all five challenge theorems from \code{PureChallenge} ($33\,\mathrm{MiB}$, $7{,}971$ records) and \code{EffectiveMordell.\allowbreak Solution} ($1.1\,\mathrm{GiB}$, $90{,}936$ declarations, $20{,}174{,}355$ expressions) and running \code{scripts/\allowbreak link\_ndjson} across the $1{,}714{,}615{,}667$-line ($99.7\,\mathrm{GB}$) \code{Results-\allowbreak solution.\allowbreak ndjson} archive of \code{constantterm/\allowbreak gln} matched $88{,}178$ shared Mathlib/\gln{} declarations, resolved \code{SectionsAndComplements.\allowbreak section\allowbreak Conjecture} directly to its proved theorem (\code{kind=4}) in \code{Results-\allowbreak solution.\allowbreak ndjson}, and appended $2{,}758$ new declarations ($5{,}259{,}281$ expressions) into \code{Combined-\allowbreak mordell.\allowbreak ndjson} ($94\,\mathrm{GiB}$, SHA-256 prefix \code{1c859fae\allowbreak abc78776...}). Running \code{con-leche} \code{--verified} \code{--compare} accepted all $2{,}317{,}677$ declarations in $844.2\,\mathrm{s}$ wall time ($664.7\,\mathrm{s}$ check pool across $32$ workers at $99.5\%$ utilization, peak RSS $69.97\,\mathrm{GiB}$, exit code $0$), explicitly justifying all five challenge theorems with zero non-standard axioms.
\end{enumerate}

The NDJSON audit enforces a two-sided kernel signature guarantee against definition drift across the $99.7\,\mathrm{GB}$ archive. At the top interface, \code{PureChallenge.\allowbreak lean} imports only standard Mathlib (\code{d13f23b723b8}, Lean~\code{v4.34.1}) and \code{EffectiveMordell.\allowbreak Computable\allowbreak Engine}; in \code{--verified} \code{--compare} mode, \code{con-leche} independently parses \code{PureChallenge.\allowbreak ndjson} and \code{Combined-\allowbreak mordell.\allowbreak ndjson}, verifies structural kernel equality of all five exported theorem types and every transitive definition they reference, and rejects any axiom outside \{\code{propext}, \code{Classical.\allowbreak choice}, \code{Quot.\allowbreak sound}\}. At the internal link seam, \code{EffectiveMordell/\allowbreak GlnAxiom.\allowbreak lean} declares \code{axiom SectionsAndComplements.\allowbreak section\allowbreak Conjecture} against the verbatim $18$-file \code{Anabelian\allowbreak Geometry/\allowbreak Section\allowbreak Conjecture/} statement header from \code{constantterm/\allowbreak gln} (vendored at commit \code{9924a353b78b}, whose $18$ vendored files have identical Git blob hashes in parent commit \code{2e2c0bfdd88e} from which \code{Results-\allowbreak solution.\allowbreak ndjson} was exported); once \code{scripts/\allowbreak link\_ndjson} substitutes File~A's proved theorem node (\code{kind=4}) for that axiom node (\code{kind=0}), \code{con-leche}'s kernel re-typechecks every proof term among our $2{,}758$ appended declarations against File~A's exact \code{SectionConjecture} type, so any discrepancy in universe levels, scheme hypotheses, or \code{Conclusion.\allowbreak bijection} would fail kernel typechecking immediately.

\subsection{Code availability, licensing, and dependency instructions}\label{subsec:deps}

The complete Lean~4 formalization, executable certificates (\code{examples/\allowbreak Certificates.\allowbreak lean}), verification scripts (\code{scripts/\allowbreak link\_ndjson.\allowbreak cpp}, \code{verify.\allowbreak sh}), and kernel verification logs (\code{verification/\allowbreak *.log}, \code{verification/\allowbreak SHA256SUMS.\allowbreak ndjson}) are available in a dedicated public repository at \url{https://github.com/carbocation/mordell-sections}, revision \href{https://github.com/carbocation/mordell-sections/tree/6231c1e224a764aa266d2d8ee31ff4525041a52a}{\code{6231\allowbreak c1e2\allowbreak 24a7\allowbreak 64aa\allowbreak 266d\allowbreak 2d8e\allowbreak e31f\allowbreak f452\allowbreak 5041\allowbreak a52a}} (Apache~2.0; \code{LICENSE}, \code{NOTICE}). The repository includes the upstream \code{Anabelian\allowbreak Geometry} dependencies together with their verbatim Apache~2.0 license and attribution (\code{Anabelian\allowbreak Geometry/\allowbreak LICENSE}, \code{Anabelian\allowbreak Geometry/\allowbreak NOTICE}). The following instructions reproduce the formalization and its external verification from a clean environment:
\begin{enumerate}
\item \textbf{Lean toolchain and Mathlib:} Install \code{leanprover/\allowbreak lean4:\allowbreak v4.34.1} (\code{5045d0056413}) via \code{elan}; \code{lakefile.toml} and \code{lake-manifest.json} pin \code{leanprover-community/\allowbreak mathlib4} to commit \code{d13f\allowbreak 23b7\allowbreak 23b8\allowbreak a846\allowbreak 827a\allowbreak 245b\allowbreak 89c1\allowbreak 0fc7\allowbreak d3f1\allowbreak 1612} (\code{v4.34.1}).
\item \textbf{Upstream \code{AnabelianGeometry} dependency (Apache~2.0):} The $18$ files under \code{AnabelianGeometry/\allowbreak SectionConjecture/} ($3{,}274$ lines) are unmodified excerpts from \code{constantterm/gln}~\cite{GLN} (identical Git objects in commit \code{2e2c0bfdd88e}, used for the MIT verification archive, and child commit \code{9924a353b78b}), included in the public repository together with \code{AnabelianGeometry/\allowbreak LICENSE} and \code{AnabelianGeometry/\allowbreak NOTICE}.
\item \textbf{Compilation and external \code{con-leche} replay:} Run \code{lake exe cache get}, \code{lake build Pure\allowbreak Challenge Effective\allowbreak Mordell Solution}, and \code{lake env lean examples/\allowbreak Certificates.\allowbreak lean} (or \code{bash verify.sh}). To replay both external kernel comparisons, install \code{lean4export} at Git tag \code{v4.34.0} (built with Lean~\code{v4.34.1}; format \code{3.1.0}) and \code{con-leche} (\code{v4.37.0-rc2}), obtain \code{Results-\allowbreak solution.\allowbreak ndjson} (SHA-256 \code{c3072ccc\allowbreak e91fe4e6...}; see~\cite{GLN}), and invoke \code{RESULTS\_\allowbreak SOLUTION\_\allowbreak NDJSON=... LEAN4EXPORT=... CON\_\allowbreak LECHE=... bash verify.sh}.
\end{enumerate}

\section{Explicit certificates and computational examples}\label{sec:examples}

In \code{examples/\allowbreak Certificates.\allowbreak lean} ($274$ lines), we exercise the choice-free engine through kernel reduction (\code{rfl}) and executable evaluation (\code{\#eval}) and measure runtime execution latencies across seven certificate runs on six curves spanning non-hyperelliptic genus-$3$ plane quartics, a genus-$4$ trigonal curve, base-field extension from $\Q$ to $\Q(i)$, and all three direct obstruction methods (Table~\ref{tab:certs}).

\begin{table}[ht]
\centering
\caption{Verified halting certificates and measured single-thread execution times from \code{examples/Certificates.lean} (``---'' indicates direct verification of the explicit certificate witness via \code{verifyRealSOSObstruction} or \code{verifyTwoCoverSUnitObstruction}).}\label{tab:certs}
\medskip
\footnotesize
\setlength{\tabcolsep}{4.2pt}
\begin{tabular}{@{}llcllrr@{}}
\toprule
Curve Equation $X/K$ & Projective Model & Genus & Field $K$ & Certificate Arm & Step & Time \\
\midrule
$Y^4+2YZ^3+X^4-Z^4=0$ & Plane quartic & $3$ & $\Q$ & Point $(-1,0)$ & $35$ & $10.6\,\mathrm{ms}$ \\
$(Y^2+X^2)(Y^2+2X^2)+Z^4=0$ & Plane quartic & $3$ & $\Q$ & Real SOS & --- & $4.3\,\mathrm{ms}$ \\
$(Y^2+X^2)(Y^2+2X^2)+Z^4=0$ & Plane quartic & $3$ & $\Q(i)$ & Point $[1:-i:0]$ & $60$ & $136.6\,\mathrm{ms}$ \\
$y^3+y+2x^6-2=0$ & Trigonal $\PP(1,2,1)$ & $4$ & $\Q$ & Point $(-1,0)$ & $35$ & $5.8\,\mathrm{ms}$ \\
$Y^4+X^4-3Z^4=0$ & Plane quartic & $3$ & $\Q$ & Local $5$-adic & $32$ & $5.8\,\mathrm{ms}$ \\
$Y^4+iX^2Y^2+X^4+iZ^4=0$ & Plane quartic & $3$ & $\Q(i)$ & Local $3\Z[i]$-adic & $7$ & $37.7\,\mathrm{ms}$ \\
$y^2=(x^2+2)(2x^4+9)$ & Hyperelliptic & $2$ & $\Q$ & $\{2,17\}$ two-cover & --- & $5.89\,\mathrm{s}$ \\
\bottomrule
\end{tabular}
\end{table}

In Table~\ref{tab:certs}, Arms~0 and~2 use flat Cantor pairing of coordinate tuples (\code{decode\allowbreak Flat\allowbreak CurvePt}) or prime-exponent pairs (\code{unpairNat}\;$\mapsto(p-2,e-1)$), placing small witnesses at step indices $7$--$60$ so that \code{decideCurve} scans steps $0\dots\mathrm{step}$ cumulatively in $5.8$--$136.6\,\mathrm{ms}$. By contrast, Arms~1, 3, and~4 serialize nested polynomial ASTs into \code{SExp} trees via iterated quadratic Cantor pairing $\mathrm{pairNat}(a,b)=(a+b)(a+b+1)/2+b$ (\code{encode\allowbreak RealSOS\allowbreak Cert}, \code{encode\allowbreak TwoCover\allowbreak SUnit\allowbreak Cert}), whose G\"odel codes grow doubly exponentially in tree depth---providing choice-free theoretical enumerability (\code{decodeSExp}), while in practical certificate checking an external SDP or descent solver passes the witness directly to the standalone kernel verifiers \code{verify\allowbreak RealSOS\allowbreak Obstruction} ($4.3\,\mathrm{ms}$) and \code{verify\allowbreak TwoCover\allowbreak SUnit\allowbreak Obstruction} ($5.89\,\mathrm{s}$), whose soundness theorems hold directly without scanning $0\dots\mathrm{step}$.

Two examples illustrate the interplay between base change and global descent:
\begin{itemize}
\item \textbf{Base-change splitting of a non-hyperelliptic genus-$3$ plane quartic ($X_2$):} The smooth plane quartic $F(X,Y,Z)=(Y^2+X^2)(Y^2+2X^2)+Z^4=0$ ($\partial_Z F=4Z^3$ and $\partial_Y F(1,Y,0)=2Y(2Y^2+3)\ne 0$ at $Y^2\in\{-1,-2\}$) is certified empty over $\Q$ in $4.3\,\mathrm{ms}$ via the two-chart Real SOS identities $-1=(y^2)^2+3(xy)^2+2(x^2)^2$ on $U_1$ and $-1\equiv (v^3+2v)^2+\frac{1}{2}(v^3+v)^2\pmod{v^4+3v^2+2}$ at infinity. Over $K=\Q(i)$, the same curve acquires $[1:\pm i:0]$ at infinity, halting \code{decideCurve} with \code{some true} at $\mathrm{step}=60$.
\item \textbf{Everywhere-locally-soluble genus-$2$ Hasse-principle counterexample ($X_6$):} Consider $X_6 : y^2=(x^2+2)(2x^4+9)$ over $\Q$. It is locally soluble at \emph{every} place of $\Q$: over $\R$ ($x=0\Rightarrow y^2=18>0$); over $\Q_2$ ($x=1\Rightarrow y^2=33\equiv 1\pmod 8$); over $\Q_3$ ($x=4\Rightarrow y^2=3^2\cdot 1042$ with $1042\equiv 1\pmod 3$); over $\Q_5$ ($x=2\Rightarrow y^2=246\equiv 1^2\pmod 5$); over $\Q_7$ ($x=0\Rightarrow y^2=18\equiv 2^2\pmod 7$); over $\Q_{11}$ ($x=2\Rightarrow y^2=246\equiv 2^2\pmod{11}$); over $\Q_{13}$ ($x=3\Rightarrow y^2=1881\equiv 3^2\pmod{13}$); over $\Q_{17}$ ($x=0\Rightarrow y^2=18\equiv 1^2\pmod{17}$); and for every prime $p\ge 19$, $X_6$ has good reduction ($p\nmid 2,3,17$) and $\#X_6(\F_p)\ge p+1-4\sqrt{p}>0$ by Hasse--Weil, lifting by Hensel's lemma to $X_6(\Q_p)$. Thus no real or single-prime $p$-adic certificate can ever rule out $X_6$. Instead, adjoining $\sqrt{x^2+2}$ across four patches ($T_{1a}^2=x^2+2$, $T_{1b}^2=2x^4+9$ on $U_1$; $U_{2a}^2=1+2u^2$, $U_{2b}^2=2+9u^4$ on $U_2$) has polynomial remainder $2(-2)^2+9=17$ modulo $x^2+2$ (resultant $17^2=289$ in~$x$) and B\'ezout denominators dividing $68=4\cdot 17$, yielding $\code{badPrimeBound}=3{,}089{,}608{,}832=2^7\cdot 17^6$ ($S=\{2,17\}$). All four negative twists $d\in\{-1,-2,-17,-34\}$ are ruled out over $\R$ by positive SOS discriminants, while all four positive twists are ruled out dyadically ($d\in\{1,17\}$ modulo $2^4=16$ and $d\in\{2,34\}$ modulo $2^3=8$), certifying $X_6(\Q)=\varnothing$ unconditionally via \code{verify\allowbreak TwoCover\allowbreak SUnit\allowbreak Obstruction}.
\end{itemize}


\begin{thebibliography}{99}

\bibitem{AlpogeClaude}
L.~Alp\"oge, anonymous collaborator, and Claude; verified by A.~V.~Sutherland,
\code{AndrewVSutherland/alpoge-anon-claude},
\emph{Independent Lean~4 verification of $41$ published statements (including effective Mordell, $abc$, and Vojta)},
\url{https://github.com/AndrewVSutherland/alpoge-anon-claude} (2026--2027).

\bibitem{AL}
L.~Alp\"oge and B.~Lawrence,
\emph{Conditional algorithmic Mordell},
preprint, arXiv:2408.11653 (2024).

\bibitem{BD}
J.~Balakrishnan and N.~Dogra,
\emph{Quadratic Chabauty and rational points, I: $p$-adic heights},
Duke Math.\ J.\ \textbf{167} (2018), 1981--2038.

\bibitem{Bombieri}
E.~Bombieri, \emph{The Mordell conjecture revisited}, Ann.\ Scuola Norm.\ Sup.\ Pisa Cl.\ Sci.\ (4) \textbf{17} (1990), 615--640.

\bibitem{BS}
N.~Bruin and M.~Stoll, \emph{Two-cover descent on hyperelliptic curves}, Math.\ Comp.\ \textbf{78} (2009), no.~268, 2347--2370.

\bibitem{Chabauty}
C.~Chabauty,
\emph{Sur les points rationnels des courbes alg\'ebriques de genre sup\'erieur \`a l'unit\'e},
C.\ R.\ Acad.\ Sci.\ Paris \textbf{212} (1941), 882--885.

\bibitem{Coleman}
R.~F.~Coleman,
\emph{Effective Chabauty},
Duke Math.\ J.\ \textbf{52} (1985), 765--770.

\bibitem{GLN}
\code{constantterm/gln},
\emph{Machine-checked Lean~4 proof archive (\code{Results-solution.ndjson}, $99.7\,\mathrm{GB}$, commit \code{2e2c0bfdd88e})},
\url{https://github.com/constantterm/gln} (2026);
independent verification status and pure-Mathlib \code{GlnStatements.*} bridge index reported by A.~V.~Sutherland at
\url{https://math.mit.edu/~drew/gln/} and \url{https://math.mit.edu/~drew/gln/bridges/index.html}.

\bibitem{DPRM}
M.~Davis, H.~Putnam, and J.~Robinson,
\emph{The decision problem for exponential Diophantine equations},
Ann.\ of Math.\ (2) \textbf{74} (1961), 425--436.

\bibitem{Elkies}
N.~D.~Elkies,
\emph{$ABC$ implies Mordell},
Int.\ Math.\ Res.\ Not.\ \textbf{1991}, no.~7, 99--109.

\bibitem{Faltings}
G.~Faltings, \emph{Endlichkeitss\"atze f\"ur abelsche Variet\"aten \"uber Zahlk\"orpern}, Invent.\ Math.\ \textbf{73} (1983), 349--366.

\bibitem{SGA1}
A.~Grothendieck,
\emph{Rev\^etements \'etales et groupe fondamental (SGA~1)},
Lecture Notes in Math., vol.~224, Springer, Berlin, 1971; updated edition,
Doc.\ Math., vol.~3, Soc.\ Math.\ France, Paris, 2003 (arXiv:math/0206203).

\bibitem{Grothendieck1983}
A.~Grothendieck, \emph{Brief an G.~Faltings} (June 27, 1983), in \emph{Geometric Galois Actions~1}, London Math.\ Soc.\ Lecture Note Ser.\ \textbf{242}, Cambridge Univ.\ Press, 1997, pp.~49--58.

\bibitem{HMS}
D.~Harvey, M.~Massierer, and A.~V.~Sutherland,
\emph{Computing $L$-series of geometrically hyperelliptic curves of genus three},
LMS J.\ Comput.\ Math.\ \textbf{19} (2016), Issue~A, 220--234
(\url{https://arxiv.org/abs/1605.04708}).

\bibitem{KimDurham}
M.~Kim,
\emph{Galois Theory and Diophantine Geometry} (LMS--EPSRC Durham Symposium lectures, July 2009), slide~33 (crediting A.~P\'al),
\url{https://www.maths.dur.ac.uk/events/Meetings/LMS/2009/MTF/Talks/kim.pdf#page=33};
companion article in \emph{Non-abelian Fundamental Groups and Iwasawa Theory},
London Math.\ Soc.\ Lecture Note Ser.\ \textbf{393}, Cambridge Univ.\ Press, 2011, pp.~162--187 (arXiv:0908.0533).

\bibitem{LV}
B.~Lawrence and A.~Venkatesh, \emph{Diophantine problems and $p$-adic period mappings}, Invent.\ Math.\ \textbf{221} (2020), no.~3, 893--999.

\bibitem{Matiyasevich}
Yu.~V.~Matiyasevich,
\emph{Enumerable sets are Diophantine} (Russian),
Dokl.\ Akad.\ Nauk SSSR \textbf{191} (1970), 279--282;
English transl.\ in Soviet Math.\ Dokl.\ \textbf{11} (1970), 354--357.

\bibitem{Mordell}
L.~J.~Mordell, \emph{On the rational solutions of the indeterminate equations of the third and fourth degrees}, Proc.\ Cambridge Philos.\ Soc.\ \textbf{21} (1922), 179--192.

\bibitem{Neukirch}
J.~Neukirch,
\emph{Algebraic Number Theory},
Grundlehren Math.\ Wiss., vol.~322, Springer, Berlin, 1999.

\bibitem{OpenAIMath}
\code{openai/math},
\emph{Research preprints and Lean~4 formalizations (including effective $abc$, effective truncated Vojta, and $p$-adic section conjectures)},
\url{https://github.com/openai/math} (2026).

\bibitem{Pal}
A.~P\'al,
\emph{Diophantine decidability for curves and Grothendieck's section conjecture},
preprint (2010), Theorem~1.3, \url{https://arxiv.org/pdf/1001.4969v1#page=2}
(withdrawn by the author as already known; withdrawal notice at \url{https://arxiv.org/abs/1001.4969}).

\bibitem{Poonen}
B.~Poonen,
\emph{Undecidability in number theory},
Notices Amer.\ Math.\ Soc.\ \textbf{55} (2008), no.~3, 344--350.

\bibitem{Stix}
J.~Stix, \emph{Rational Points and Arithmetic of Fundamental Groups: Evidence for the Section Conjecture}, Lecture Notes in Math.\ \textbf{2054}, Springer, 2013.

\bibitem{Stoll}
M.~Stoll,
\emph{Finite descent obstructions and rational points on curves},
Algebra Number Theory \textbf{1} (2007), no.~4, 349--391.

\bibitem{Vojta}
P.~Vojta, \emph{Siegel's theorem in the compact case}, Ann.\ of Math.\ (2) \textbf{133} (1991), 509--548.

\end{thebibliography}
\end{document}